\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Exact patches and zero topological entropy on the real line},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\title{Exact patches and zero topological entropy on the real line\\[3pt]
\large Sharp quadratic separated-set growth}
\author{Daniel Cahill\\Independent researcher\\
\small \href{https://orcid.org/0009-0009-0829-9389}{ORCID 0009-0009-0829-9389} \quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
A sparse uniformly discrete set with increasing logarithmic gaps has positive
patch-counting entropy but a compact translation hull of zero topological
entropy. This revised paper sharpens the earlier cubic bound for the
separated-set count on the very same hull: at every fixed positive scale the
count is at most quadratic, and at every fixed scale at most $1/8$ it is
eventually at least $n^2/64$. Hence its polynomial entropy is exactly two.
The upper estimate uses an explicit finite code for slowly varying gaps; the
lower estimate uses genuine translates with two independently adjustable
visible points. The local distance is the original exact two-shift metric,
not a rubber or approximate-matching distance.
\end{abstract}

\section{The same sparse example and the sharper result}
The first version \cite{prior} addressed Baake, Lenz and Richard's
relative-denseness question \cite[Theorem 1 and Remark 2(b)]{blr} by setting
\[
 a_0=0,\qquad g_i=2+\log(i+1),\qquad a_{i+1}=a_i+g_i,
 \qquad X=\{a_i:i\in\N\}.
\]
Write $B_D=[-D,D]$. The set $X$ is infinite, closed, uniformly discrete
with packing radius one, and has no finite covering radius.
Indeed the gaps increase from two to infinity and $X\subset[0,\infty)$.
For $D\ge0$, let $J=\lfloor e^{D-2}\rfloor$.
The exact patches $(X-a_i)\cap B_D$ at $0\le i\le J$ are distinct,
since their smallest positive point (if present) distinguishes them.
All $i>J$ give just $\{0\}$. Thus the set of exact centred patches
$p_X(D)$ satisfies
\[
 e^{D-2}\le J+1\le |p_X(D)|\le J+2\le e^{D-2}+2.
\]
There is finite local complexity and $\log |p_X(n)|/(2n)\to1/2$.
The original Delone-set theorem is not contradicted under its stated
hypotheses; loss of relative denseness is essential here. The $2$-adic
results of Hauser \cite[Theorem 4.4]{hauser} concern a different setting.

\newpage
For closed subsets $Y,Z\subset\R$, put $Y\sim_s Z$ if $s>0$ and there
are $u,v\in[-s,s]$ for which
\[
 (Y-u)\cap B_{1/s}=(Z-v)\cap B_{1/s}.
\]
The original metric is
$d(Y,Z)=\inf(\{1/\sqrt2\}\cup\{s:Y\sim_s Z\})$.
The metric, joint continuity of translations, and compactness of the
orbit closure were proved in \cite{prior} and are retained without
changing the formal model. In particular
\[
 \Omega=\{X-t:t\in\R\}\cup\{\{y\}:y\in\R\}\cup\{\varnothing\}.
\]
For completeness, exact local agreement is equivalent to membership in
the closure: absorb the two shifts into the translating parameter on a
larger window. A hull element containing two points therefore agrees on
arbitrarily large windows with one of finitely many translates, because
the index of the first matching point is bounded by the gap cutoff for
their separation. The singletons and empty set form a compact family;
away from a bounded translation range a window contains at most one
point. This yields the stated compactness together with joint continuity.

Let $N(n,\varepsilon)$ be the largest size of a subset of $\Omega$ with
the property that every distinct pair $Y,Z$ has some $x\in[-n,n]$
with $d(Y-x,Z-x)>\varepsilon$. The original proof establishes existence
of this finite maximum, including its identification with the genuine
compact metric action. The prior upper bound was $O_\varepsilon(n^3)$.

\begin{theorem}
For every fixed $\varepsilon>0$ there is $C_\varepsilon>0$ with
$N(n,\varepsilon)\le C_\varepsilon n^2$ for all sufficiently large
integer $n$. For every fixed $0<\varepsilon\le1/8$,
\[
 N(n,\varepsilon)\ge n^2/64
 \quad\text{for all sufficiently large }n.
\]
For each such small scale the logarithmic ratio tends to two.
Consequently
\[
 \lim_{\varepsilon\downarrow0}\limsup_{n\to\infty}
 \frac{\log N(n,\varepsilon)}{\log n}=2.
\]
The earlier conclusions $h_{\mathrm{pc}}=1/2$ and $h_{\mathrm{top}}=0$
for this same set and hull still hold.
\end{theorem}

\begin{lemma}
If $Y=X-t$ and $Z=X-t'$ with $|t-t'|\le s$, the two sets have distance
at most $s$ at every observation center. If $x\in Y$ and
$|z-x|\ge1/2$ for all $z\in Z$, then $d(Y-x,Z-x)\ge1/4$.
\end{lemma}
\begin{proof}
For the first assertion the shifts $0,t-t'$ give exact agreement globally.
For the second, a witness $r<1/4$ would put the point $-u$ in the
left-hand closed window, and hence force $x+v-u\in Z$ within distance
$2r<1/2$ of $x$. The cap is larger than $1/4$ as well.
\end{proof}

\newpage
\section{Upper bound: a finite code}
Fix $K\ge4$ with $s=1/K\le\varepsilon$, put
$\delta=1/(4K)$ and $M=n+K+2$. We distinguish empty windows in $B_M$,
windows with a single point $y$, and genuine translates having at least
two points there. For a translate write $y=a_i-t$ for its first visible
point; all further visible points have the form
$y+b_i(k)$, where $b_i(k)=a_{i+k}-a_i$, $k\in\N$.
This representation is valid for closed windows including their endpoints.

Set $I=\lceil M^2/\log M\rceil$, for all sufficiently large $M$.
Since $1\le\log M\le M$,
\[
 M\le I\le\frac{2M^2}{\log M},\qquad
 \log I\le 3\log M,\qquad
 a_I\le I(2+\log I)\le10M^2.
\]
For translates with $i\le I$ the parameter $t=a_i-y$ lies between
$-M$ and $a_I+M$; floor binning of $K(t+M)$ thus gives at most
$12KM^2+1$ slots. Equal bins imply $|t-t'|<s$.
Empty windows have a common code; one-point windows use the floor of
$4K(y+M)$, with at most $8KM+1$ slots. Equal one-point codes align by
shifts $0,z-y$. At an observation center $|x|\le n$ each of the
two tested windows is contained in $B_M$, since $K+s<K+2$.
Empty and singleton equal codes therefore give distance at most $s$.

For a tail translate $i>I$, the previous point is outside $B_M$,
so $0\le y+M<g_i$. Two visible points imply $g_i\le2M$.
Let $G=2^j$ be the unique dyadic value with $G\le g_i<2G$.
Use the pair of nonnegative integer slots
\[
 \left(
 \left\lfloor\frac{(g_i-G)16KM}{G}\right\rfloor,
 \quad 8KG+\lfloor4K(y+M)\rfloor
 \right).
\]
The gap slot is $<16KM$ and the phase slot lies in $[8KG,16KG)$.
These phase intervals are disjoint for distinct dyadic $G$, and the
phase slot is $<32KM$ because $G\le2M$. Thus the tail needs at most
$(16KM+1)(32KM+1)$ codes, without a separate third slot for the dyadic
class. The four sectors together have at most
\[
 1+(8KM+1)+(12KM^2+1)+(16KM+1)(32KM+1)
 \le C_K M^2,
\]
where $C_K=1+(8K+1)+(12K+1)+(16K+1)(32K+1)$.
Only equality of codes remains to be checked in the tail.

\newpage
\section{Exact tail alignment}
If two tail codes agree, their dyadic $G$ agree and their anchors
$y,z$ and starting-index gaps $g_i,g_j$ satisfy
\[
 |y-z|<\delta,\qquad |g_i-g_j|<\frac{\delta G}{4M}.
\]
Write $p_k=y+b_i(k)$ and $q_k=z+b_j(k)$.
The increments of the gaps obey
\[
 0\le g_{i+r}-g_i
 =\log\left(1+\frac{r}{i+1}\right)\le\frac{r}{i+1},
 \qquad
 0\le b_i(k)-kg_i\le\frac{k^2}{2(i+1)}.
\]
If either $p_k$ or $q_k$ lies in $B_M$, positivity and monotonicity of
the gaps give $kG\le2M$. Since $i,j>I\ge M$, both starting gaps
are at least $\log M$ and $2G\ge\log M$.
Hence $k\log M\le4M$ and
\[
 \frac{k^2}{2(i+1)}
 \le \frac{8}{\log M}\le\delta
\]
for sufficiently large $M$, and the same bound holds for $j$.
It follows by the triangle inequality that
\[
 |p_k-q_k|
 \le |y-z|+k|g_i-g_j|+2\delta
 <\delta+\delta/2+2\delta<s.
\]
This estimate applies whenever either indexed point is in $B_M$.

Fix an observation center $|x|\le n$. Call an index relevant if
$|p_k-x|\le K+s$ or $|q_k-x|\le K+s$. Such a point lies in $B_M$,
so the estimate just proved puts both points within $K+2s\le K+1$
of $x$. For $M$ sufficiently large, $\log M>2(K+3)$.
Successive points in either tail list are separated by at least
$\log M$, so there cannot be two different relevant indices.
If the unique relevant index is $k$, set $d_0=q_k-p_k$.
If there is none, set $d_0=0$. In either case $|d_0|\le s$.

We now compare the exact closed windows using shifts $0,d_0$.
Both test windows are physically inside $B_M$. A hit on the first
side has relative coordinate $w$ with $|w|\le K$ and
$w+x=p_k$ for a relevant index $k$. Then
$w+x+d_0=q_k$, so the second window contains the same coordinate
$w$. Conversely a hit $w+x+d_0=q_k$ on the second side has
$|q_k-x|\le K+s$, and therefore $w+x=p_k$ on the first side.
The case with no relevant index has empty test windows.
Thus equality holds on both sides, including their boundaries.
Equal tail codes cannot give a pair separated at scale
$\varepsilon$. Every separated family injects into the finite code
space, so $N(n,\varepsilon)\le C_KM^2\le4C_Kn^2$ eventually.

\newpage
\section{Lower bound and the polynomial entropy}
For integer $n\ge8$ choose the two grids
\[
 p=-3n/4+u,\qquad q=n/2+v,\qquad
 u,v\in\{0,1,\ldots,\lfloor n/4\rfloor\}.
\]
In particular $-3n/4\le p\le-n/2$ and $n/2\le q\le3n/4$.
Take $n>g_8$. For $h=q-p\ge n$, choose the least $i$ with $g_i\ge h$.
Then $i>8$ and
\[
 g_{i-1}<h\le g_i<h+1/8,\qquad g_{i-1}>h-1/8
\]
because $g_i-g_{i-1}\le1/i$.
The genuine translate $Y_{p,q}=X-(a_i-p)$ has a point at $p$ and its
next point is $r=p+g_i\in[q,q+1/8)$. The preceding point lies
strictly to the left of $-n-1$, and the point after $r$ lies to the
right of $n+1$: the preceding gap exceeds $h-1/8$ and the following
gap is at least $h\ge n$. All other points lie farther outside.
Both $p$ and $r$ themselves lie in $B_n$.

For two different grid pairs, if the left points differ, use the
left point of the first translate as an observation center. The other
left point differs by at least one, its right point is in the positive
interval, and all other points are remote. If the left points are
equal, the right grid values differ by at least one. Their actual
right points differ by at least $3/4$, even allowing the two error
bounds of $1/8$. Use the actual right point of the first translate as
center; the other translate again has every point at distance at
least $1/2$ from it. The lemma gives a local distance at least $1/4$
and hence separation for every $0<\varepsilon\le1/8$. In particular
the translates are distinct. Their number is
\[
 (\lfloor n/4\rfloor+1)^2\ge n^2/64 .
\]

For each fixed $0<\varepsilon\le1/8$, the upper and lower bounds
squeeze $\log N(n,\varepsilon)/\log n$ between
$2-\log64/\log n$ and $2+\log C_\varepsilon/\log n$ for large $n$.
Both tend to two. The right-hand limit as the scale tends to zero
is therefore two. This is the separated-set form of polynomial
entropy (cf. \cite[\S2]{gm}). The symmetric observation interval
$[-n,n]$ is equivalent to $[0,2n]$ by translating both configurations
by the same amount, a bijection of the invariant hull. The constant
factor in duration does not affect the logarithmic exponent.
The corresponding time-one exponent agrees by uniform continuity
of the compact continuous action over a bounded time interval.
This last equivalence is contextual mathematical interpretation, not a separately named Lean theorem.
In contrast, dividing $\log N(n,\varepsilon)$ by $2n$ as in
topological entropy gives zero.

\newpage
\section{Formal correspondence and scope}
The earlier proof of the compact metric hull, finite patch complexity,
positive patch-counting entropy, and zero topological entropy is
preserved in the pinned source. The added proof covers the identical
objects $X$, $\Omega$, exact metric, and maximum separated family.
It establishes these four literal endpoints in
\texttt{Sparse.PH2\_full}:
\begin{itemize}
\item for every real $\varepsilon>0$, an eventual upper bound
      $N(n,\varepsilon)\le C_\varepsilon n^2$;
\item for every $0<\varepsilon\le1/8$, an eventual lower bound
      $n^2/64\le N(n,\varepsilon)$;
\item the fixed-scale logarithmic-ratio limit two for every such scale;
\item the right-hand limit two for the limsup polynomial entropy.
\end{itemize}
The new modules are \texttt{PHBase}, \texttt{PHTail},
\texttt{PHEncode}, \texttt{PHLower} and \texttt{PHMain}.
They prove the exact window comparison and anchor rule, the cutoff and
logarithmic drift, the finite code with its disjoint dyadic classes,
the genuinely separated grid of translates, and the final two limits.
The inherited \texttt{Sparse.actual\_separation} relates the
set-based count to the compact metric action; the old
\texttt{Sparse.counterexample} remains unchanged. The formal proof does
not replace the windows by approximate matching or assume the growth
of the count. The accompanying source includes exact dependency pins
and a dedicated audit for the new endpoint. Two independent fresh
builds of the exact source succeeded with Lean 4.19.0, pinned Mathlib
and kernel trust level zero. Each built all 18 local modules, including
the two audit modules, from zero local compiled objects. The new
\texttt{PH2Audit} produced identical output for 160 distinct named
axiom checks: 157 use only the standard trio of \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}; one uses
\texttt{propext} alone, and two are axiom-free. The exact source,
dependency lock, replay script and unmodified build outputs accompany
this submission.

This is a revision of \cite{prior}, not another first answer to
Baake, Lenz and Richard's question. The quadratic growth is the new
strengthening of that example; no claim is made about arbitrary
prescribed entropies, other sequences of gaps, or the Delone case
under the original hypotheses. Daniel Cahill directed the research.
AI systems contributed to the mathematical argument, formalization,
verification and writing. Independent human peer review remains
outstanding. This revision is distributed under CC BY 4.0.

\end{document}